\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Markov sets without the endpoint H\"older estimate},pdfsubject={Sharp logarithmic powers in two complex and two real variables}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\C}{\mathbb C}

\newcommand{\grad}{\nabla}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Pn}{\mathcal P}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\GH}{\mathcal H}
\newcommand{\D}{\mathbb D}
\newcommand{\mcB}{\mathcal B}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Markov sets without the endpoint H\"older estimate\par}
\medskip
{\large Sharp logarithmic powers in two complex and two real variables\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For every $m>1$ we construct a compact set in $\C^2$ on
which the first derivatives of polynomials of degree $n$ are
bounded by $C n^m$ times the polynomial norm, but the
pluricomplex Green function is not H\"older continuous of
order $1/m$. For every $m\ge2$ we can take a compact subset
of $\R^2$, with the failure already visible at real points.
In particular the phenomenon occurs at the smallest possible
real Markov exponent.

In both constructions the first-order Markov factors are
comparable to $n^m$ and the modulus of the Green function at
every sufficiently small distance $r$ is comparable to
\[
       r^{1/m}
         \left(\frac{\log(1/r)}{\log\log(1/r)}\right)^{1-1/m}.
\]
Consequently the logarithmic power in the general estimate of
Bia{\l}as-Cie\.z and Pierzcha{\l}a cannot be reduced. The
examples also separate the two Markov brothers' inequalities
at a prescribed exponent.
\end{abstract}

\section{The endpoint question}\label{sec:intro}

Let $K\subset\C^d$ be a nonempty compact set and $\Pn_n$ the
complex polynomials of total degree at most $n$. Put
\[
 M_n(K)=\sup_{\substack{P\in\Pn_n\\\nn P_K\le1}}\nn{\grad P}_K,
 \qquad
 V_K(z)=\sup_{\substack{n\ge1,\ P\in\Pn_n\\\nn P_K\le1}}
                  \frac1n\log|P(z)| .
\]
Here $\nn{\cdot}_K$ is the supremum norm, with the Euclidean
norm for the vector of complex partial derivatives.
We use $\log0=-\infty$. The second expression is the Siciak
extremal function, also called the pluricomplex Green function.
Write
\[
        v_K(r)=\sup_{\dist(z,K)\le r} V_K(z).
\]
This is the global modulus of continuity of $V_K$ when
finite near zero. Indeed translate a polynomial by a vector
of norm at most $r$ and divide by $e^{n v_K(r)}$ to obtain
$V_K(z+h)\le V_K(z)+v_K(r)$. Interchange the points for the
other direction, and use $V_K=0$ on $K$ for equality of the
moduli.

Bia{\l}as-Cie\.z and Pierzcha{\l}a
\cite[Theorem~1.6 and Corollary~1.7]{BP}
proved that a polynomial bound for $M_n$ is equivalent to
H\"older continuity of $V_K$. The infimum of the possible
Markov exponents is the reciprocal of the supremum of the
H\"older exponents. More precisely, if
\begin{equation}\label{eq:AMI}
                           M_n(K)\le C n^m \quad(n\ge1)
\end{equation}
with $m\ge1$, their estimate in several variables is
\begin{equation}\label{eq:BP}
               v_K(r)\le C' r^{1/m}
                                (\log(e/r))^{1-1/m}
                              \qquad(0<r\le1/2).
\end{equation}
Their one-variable proof gives the endpoint $v_K(r)=O(r^{1/m})$
without a logarithm. The endpoint also holds for products of
one-variable sets \cite[Corollary~4.1]{BP}, and for $m=1$
in all dimensions by Taylor expansion.
We show that the distinction between one and several
variables is necessary. This answers negatively the question
left open immediately after \cite[Corollary~1.7, p.~4]{BP}
when the least admissible Markov exponent is attained and is
greater than one.

\begin{theorem}\label{thm:main}
For every $m>1$ there is a compact $K\subset\C^2$ with nonempty
interior such that
\begin{align}
          M_n(K)&\asymp n^m, \label{eq:Markov}\\
          v_K(r)&\asymp \GH_m(r):=
           r^{1/m}\left(\frac{\log(1/r)}{\log\log(1/r)}
                                      \right)^{1-1/m}
                                 \qquad(r\downarrow0).
                                      \label{eq:modulus}
\end{align}
For every $m\ge2$ there is a compact $K\subset\R^2$, with
nonempty real interior, satisfying the same estimates.
In the latter case the lower bound in \eqref{eq:modulus}
holds even if the supremum is restricted to real points.
The sets can be taken polynomially convex.
\end{theorem}

Thus the exponent $m$ in \eqref{eq:AMI} can be attained
while $1/m$ fails for the Green function. A decrease by
\emph{any} positive constant in the logarithmic exponent
of \eqref{eq:BP} would fail. Our examples leave an iterated
logarithm between \eqref{eq:BP} and \eqref{eq:modulus}.
The restriction $m\ge2$ for real sets is necessary.
Mapping a nondegenerate real coordinate range affinely onto
$[-1,1]$ and using the Chebyshev polynomial at an endpoint
gives $M_n(K)\ge c_K n^2$. A constant coordinate would make
$M_1$ infinite.

There is also a formulation in terms of higher derivatives.
At fixed $m$ the V.~Markov inequality asks for
\begin{equation}\label{eq:VMI}
 \nn{D^\alpha P}_K\le C^{|\alpha|}
            \frac{n^{m|\alpha|}}{(|\alpha|!)^{m-1}}\nn P_K
              \qquad(P\in\Pn_n).
\end{equation}
Baran and Bia{\l}as-Cie\.z \cite[Theorem~2.12]{BB} showed
its equivalence to the H\"older estimate with exponent $1/m$.
Theorem~\ref{thm:main} therefore separates \eqref{eq:AMI}
and \eqref{eq:VMI} at the same exponent. In
Section~\ref{sec:higher} we give a direct quantitative
separation by differentiating the witnessing polynomials.

\subsection{How the examples work}

At a selected scale we use a polynomial of degree about $N$
that is very small away from a chosen region. Inside the
region its important factor is
\[
                          (X-a)W^p,\qquad p\asymp
                                    \frac{\log N}{\log\log N}.
\]
The coordinate $W$ can vary over a relatively large set where
$X-a$ is small. Where $X-a$ is large it can vary on a much
shorter scale $w=p/N^m$. Moving by $O(w)$ then increases the
polynomial norm by a factor exponential in $p$. This explains
the lower bound $v_K(O(w))\gtrsim p/N$.

The difficulty is to prove \eqref{eq:AMI} for \emph{all}
polynomials and at the intermediate degrees. At low degrees
we split off $P(a,W)$ and use a zero in the other variable.
At high degrees we estimate the effective degree in each
direction by comparing two radii. Section~\ref{sec:complex}
gives the shorter complex construction. For real intervals
the derivative estimate at an endpoint is quadratic in the
effective degree. In Sections~\ref{sec:gaps}--\ref{sec:realgrowth}
we use gaps inside a real interval and a region with a curved
boundary to recover the same modulus, even at $m=2$.

\section{Scales and one-variable estimates}\label{sec:tools}

\subsection{Parameters}

Fix $m>1$. In both constructions we use
\[
 \alpha=\frac{m+1}2,\qquad A>\frac{4m}{m-1},\qquad B=64(m+1).
\]
For every integer $j\ge j_0$ put
\begin{equation}\label{eq:scale}
 \begin{gathered}
    N=2^{8j},\quad b=2^{-j}=N^{-1/8},\quad L=\log N,\quad
    p=\left\lfloor\frac{L}{A\log L}\right\rfloor,\quad S=\frac{BL}{N},
    \\[2pt]
        d=N^{-\alpha},\qquad w=p N^{-m},\qquad V=S^m/4 .
 \end{gathered}
\end{equation}
Here $d$ is a length. Subscripts $j$ will be restored when
several scales occur together. Take $j_0$ sufficiently large
for the estimates below. Constants may depend on $m,A,j_0$
but are independent of $j$, the polynomial and its degree $n$.
In particular $n$ is independent of $N$. We have
\begin{equation}\label{eq:ratios}
 \begin{gathered}
    w=o(V),\qquad V=o(d),\qquad d=o(1/N),\qquad 1/N=o(S),\\
    \log(S^m/w)\sim(m-1)\log L,\qquad
    (S^m/w)^p\le N^{m/A},\qquad
    \log(S/d)\sim(\alpha-1)L .
 \end{gathered}
\end{equation}
Indeed $S^m/w=B^m L^m/p$ and $p\to\infty$.
The scales satisfy
\begin{equation}\label{eq:profile}
 \frac{w_{j+1}}{w_j}\longrightarrow2^{-8m},\qquad
       \GH_m(w)\asymp p/N,\qquad
       r^{1/m}p^{1-1/m}\lesssim\GH_m(r)\quad(0<r\le S^m).
\end{equation}
These follow by taking logarithms in \eqref{eq:scale}.
A lower bound $c p/N$ at distances at most $C w$ gives
the lower bound in \eqref{eq:modulus} at every small radius,
by monotonicity and the bounded ratio of consecutive scales.

\subsection{Disks and intervals}

We use the following elementary consequences of the maximum
principle. Write $\D(c,s)$ for a closed complex disk.
A polynomial of degree at most $n$ bounded by one in a disk
of radius $s$ has norm at most $(t/s)^n$ in the concentric
disk of radius $t\ge s$, by inversion. More generally, if a
holomorphic function has bounds $1,e^E$ on concentric disks
of radii $s,H$, with $E\ge0$ and $H\ge2s>0$, then
\begin{equation}\label{eq:circle}
 \log\nn f_{\D(c,t)}\le E\,\frac{\log(t/s)}{\log(H/s)}
                          \qquad(s\le t\le H)
\end{equation}
by the three-circles theorem. A bound on a slightly enlarged
disk gives a derivative estimate on the original disk by
Cauchy's inequalities.

For the interval version let $I=[c-s,c+s]$ with $c$ real.
Let $g_I(z)$ be the logarithm of the larger modulus of the
two solutions of $z=c+s(\xi+\xi^{-1})/2$.
In particular $g_I$ vanishes on $I$ and
\begin{equation}\label{eq:ellipse}
    \cosh g_I(z)=\frac{|z-c+s|+|z-c-s|}{2s}.
\end{equation}
A polynomial of degree at most $n$ bounded by one on $I$
satisfies $\log|P(z)|\le n g_I(z)$, by applying the exterior
maximum principle in the $\xi$ variable.
If instead $f$ is holomorphic on the disk of radius $H\ge2s$
about $c$, with bounds $1$ on $I$ and $e^E$ on the disk, then
\begin{equation}\label{eq:annulus}
        \log|f(z)|\le \frac{E\,g_I(z)}{\log(H/s)}
                  \qquad(g_I(z)\le\log(H/s)).
\end{equation}
Apply the two boundary bounds to the annulus
$1\le|\xi|\le H/s$. If the inner bound is $e^{E_0}$ with
$E_0\ge0$, one can add $E_0$ to the right hand side.

With $J=1+E/\log(H/s)$ this gives
\begin{equation}\label{eq:deriv}
        \nn{f'}_I\lesssim J^2/s,\qquad |f'(c)|\lesssim J/s .
\end{equation}
In fact $g_I(z)\le\sqrt{2\dist(z,I)/s}$ by
\eqref{eq:ellipse}. Near the center $g_I(z)\le C|z-c|/s$
for $|z-c|\le s/2$, by expanding the sum of distances in
\eqref{eq:ellipse}. Use Cauchy's inequalities with radii
$c_0 s/J^2$ and $c_0 s/J$ for sufficiently small absolute
$c_0>0$. The same proof using $n g_I$ gives the usual
$O(n^2/s)$ derivative bound for polynomials on $I$.

\subsection{A Poisson estimate}

For a one-variable polynomial $P$ and $u=\log^+|P|$,
\begin{equation}\label{eq:poisson}
         u(x\pm\mathrm i y)\le
         \frac1\pi\int_{\R}u(t)\frac{y\dd t}{(x-t)^2+y^2}
                        \qquad(y>0).
\end{equation}
One can see this by factoring $P$. The Poisson integral
of $\log|t-\lambda|$ at $x+\mathrm i y$ is
$\log|x-\re\lambda+\mathrm i(y+|\im\lambda|)|$,
by the half-plane Poisson formula or direct integration.
It majorizes the logarithm of the distance to $\lambda$ at
either of the two points. Sum and take the positive part.

In particular a real-axis bound $u(t)\le E+F|t|^\gamma$,
$0<\gamma<1$, gives $u(z)\le E+C_\gamma F|z|^\gamma$
by scaling. We will also use the same implication for
$\GH_m$ near zero. More precisely if $u(t)\le C\GH_m(|t|)$
for $|t|\le r_0$ and $u(t)\le C\log(2+|t|)$ outside, then
$u(z)\lesssim\GH_m(|z|)$ for small $|z|$. The function
$\GH_m$ is increasing near zero and
$\GH_m(t)/t^{1/m}$ is decreasing there.
For $r=|z|$ the integral over $|t|\le2r$ costs
$O(\GH_m(r))$. Up to $r_0$, use the bound
$C\GH_m(r)(|t|/r)^{1/m}$ and the kernel estimate $C r/t^2$.
The remaining integral is $O(r)$. The constants in these
implications are uniform under uniform hypotheses.

\section{Two complex variables}\label{sec:complex}

For each $j$ let $\zeta_j=\sqrt{1-b_j^2}+\mathrm i b_j$.
At this scale write $\zeta=\zeta_j$ and $a=(1-d)\zeta$.
Use coordinates $(X,W)$. For each $j$ include the polydisks
\begin{align}
 & |X-\zeta/2|\le1/2-t,\quad |W|\le t^m,
                       && S\le t\le1/4,\label{eq:complexbase}\\
 & |X-a|\le V,\quad |W|\le V,\label{eq:complexbox}\\
 & |X-a|\le d,\quad |W|\le w.\label{eq:complexthin}
\end{align}
Let $K$ be the closure of their union over $j$.
This bounded closed set has interior. In every block
the $X$ coordinates belong to $\D(\zeta/2,1/2)$, since
$V<d<1/2$. Although the first family fills most of the
region used for the estimates, the two smaller polydisks
serve different purposes. In \eqref{eq:complexbox} the
second coordinate can vary farther than in
\eqref{eq:complexthin}. The reverse holds in the first
coordinate.

\subsection{The derivative bound}

Let $P\in\Pn_n$ with $\nn P_K\le1$, $n\ge1$.
For points of \eqref{eq:complexbase} we have
\begin{equation}\label{eq:cbase}
     \log|P(X+h,W+k)|\le C n r^{1/m}
              \qquad(|h|,|k|\le r,\ 0<r<r_0).
\end{equation}
For $t\le1/8$ use the polydisk at $t+r^{1/m}$ and expand
the first coordinate back by $r+r^{1/m}$. For $t\ge1/8$
both radii are bounded below and ordinary disk growth in
each coordinate suffices. Taking $r=c n^{-m}$ proves the
derivative bound on this part. The same argument, starting
at $t=S+r^{1/m}$, shows
\begin{equation}\label{eq:ccrude}
 \log|P(X,W)|\le C n(S+r^{1/m})
                  \quad (|X-a|\le d+r,\ |W|\le V+r)
\end{equation}
for small $r$. This covers $n\le1/S$ by Cauchy's inequalities.
We will also use the precise bound
\begin{equation}\label{eq:outer}
         |P(X,W)|\le e^{8nS}
               \qquad(|X-a|\le S,\ |W|\le S^m)
\end{equation}
from the disk at $S$. The first radius expands by at most
$2S$ from an initial radius at least $1/4$.

Suppose $n>1/S$. In any coordinate of
\eqref{eq:complexbox} or \eqref{eq:complexthin} whose
radius $R$ is at least $V$, double that radius and apply
\eqref{eq:outer}, keeping the other coordinate fixed.
At radius $R+n^{-m}/8$ the logarithmic upper bound from
\eqref{eq:circle} is at most
$C n S n^{-m}/V\le C_m$. This gives the required derivative
estimate. It remains to treat $W$ in \eqref{eq:complexthin}.

Fix a small $\epsilon>0$ and first suppose $n\ge\epsilon N$.
For each fixed $X$ in the thin polydisk, compare the radii
$w$ and $S^m$. On $|W|\le w+n^{-m}/8$ we obtain
\begin{equation}\label{eq:high}
 \log |P|\le
    8 n S\frac{\log(1+n^{-m}/(8w))}{\log(S^m/w)}
                  \lesssim (N/n)^{m-1}\le\epsilon^{1-m}.
\end{equation}
We used \eqref{eq:ratios}, in particular $p\log L\asymp L$.

Now take $1/S<n<\epsilon N$. On the same enlarged $W$ disk
we have $|W|\le V$ for large $j_0$, so $|P(a,W)|\le1$
by \eqref{eq:complexbox}. By \eqref{eq:outer}, the difference
$P(X,W)-P(a,W)$ is bounded by $2e^{8nS}$ for $|X-a|\le1/N$.
It vanishes at $a$. Schwarz's lemma therefore gives
\begin{equation}\label{eq:low}
       |P(X,W)-P(a,W)|
        \le 2e^{8nS} N d
        \le 2 N^{1-\alpha+8\epsilon B}
                            \qquad(|X-a|\le d).
\end{equation}
Take $8\epsilon B<\alpha-1$. This shows why the value
at $X=a$ was separated before applying the estimate.
Cauchy's inequalities now yield \eqref{eq:AMI} on all
the polydisks, and continuity gives it on their closure.

\subsection{A matching polynomial and the lower bounds}

Set $F_\zeta(X)=(1+\bar\zeta X)/2$ and
\begin{equation}\label{eq:complexwitness}
        P_j=F_\zeta(X)^N(X-a)W^p,\qquad H_j=d w^p .
\end{equation}
We claim $\nn{P_j}_K=H_j$ for all sufficiently large $j$.
The bound is attained in \eqref{eq:complexthin} at $(\zeta,w)$.
On \eqref{eq:complexbox}, division by $H_j$ gives at most
\[
                  (V/d)(V/w)^p\le N^{-m+\alpha+m/A+o(1)}=o(1).
\]
On \eqref{eq:complexbase} we have $|F_\zeta|\le1-t/2$.
The function $e^{-Nt/2}t^{mp}$ is decreasing for $t\ge S$.
Thus the ratio is at most $2 N^{-B/2+\alpha+m/A}$.

On any other block with direction $\zeta'$,
\begin{equation}\label{eq:angle}
        |F_\zeta(X)|\le
        \tfrac12\big(|1+\bar\zeta\zeta'/2|+1/2\big)
              \le 1-c|\zeta-\zeta'|^2 .
\end{equation}
This follows by squaring the inner modulus.
Here $|\zeta-\zeta'|\ge b_j/2$ by the imaginary parts.
The resulting bound $2e^{-c' N^{3/4}}$ is $o(H_j)$ since
$\log(1/H_j)=O(pL)$. The claim follows.

At $(\zeta,2w)$, whose distance to $K$ is at most $w$,
the modulus of $P_j/H_j$ is $2^p$. Thus
$v_K(w)\ge p\log 2/(N+p+1)$ and \eqref{eq:profile} gives
the asserted lower bound. The $W$ derivative at $(\zeta,w)$
has modulus $p/w=N^m$ after normalization. Since the degree
is asymptotic to $N$ and consecutive $N$'s have bounded
ratio, monotonicity gives the lower bound in \eqref{eq:Markov}
at all large degrees.

\subsection{Upper bound for this example}

It suffices to prove the normalized logarithmic estimate
$\log |P|/n\lesssim\GH_m(r)$ on the complex $r$ neighborhoods
of the displayed polydisks, uniformly for small $r$. Equation
\eqref{eq:cbase} covers the first family. For $r\ge V/2$
use \eqref{eq:ccrude} for the two smaller polydisks.
For $r<V/2$ the square polydisk \eqref{eq:complexbox} gives
a bound $C S r/V\lesssim r^{1/m}$ by \eqref{eq:outer}
and \eqref{eq:circle}, enlarging both radii together by the
same factor. This last application can be made on each line
through the center.

For \eqref{eq:complexthin} first fix $|X-a|\le d$.
On $|W|\le w+r$ the normalized bound is
$8S\log(1+r/w)/\log(S^m/w)$. Expand in $X$ to radius $d+r$
using \eqref{eq:outer} on radius $S$ and
\eqref{eq:circle}, adding at most
$8S\log(1+r/d)/\log(S/d)$. The sum is at most
\[
            C \frac{p}{N}\log(1+r/w)
            \le C_m\frac{p}{N}(r/w)^{1/m}
            \lesssim\GH_m(r).
\]
Use \eqref{eq:profile} in the last step. Neighborhoods of
the closure follow by approximation, or by using $2r$.

\section{An interval with separated gaps}\label{sec:gaps}

We prepare the real construction. To obtain the case $m=2$
it will be important that the small pieces lie near
\emph{interior} points of an interval. We first give a
uniform estimate for the one-variable sets used in the proof.

\subsection{A comparison by semicircles}

Let $E$ be obtained from $[-1,1]$ by deleting finitely or
countably many disjoint open intervals $I$ contained in
$[-1/4,1/4]$. Write $c_I$ and $l_I$ for their centers and
half-lengths. Assume
\begin{equation}\label{eq:interaction}
         \sup_I\sum_{J\ne I}\frac{l_J^2}{\dist(I,J)^2}
                              \le 1/2 .
\end{equation}
Let $P$ be a one-variable polynomial of degree at most
$n\ge1$ bounded by one on $E$, and set $u=\log^+|P|/n$.

\begin{lemma}\label{lem:gap}
There is an absolute constant $C$ such that
\begin{equation}\label{eq:semi}
        u(x)\le C\sqrt{l_I^2-(x-c_I)^2}\qquad(x\in I).
\end{equation}
In particular $u(z)\lesssim\sqrt{\dist(z,E)}$ for
$\dist(z,E)\le1$, uniformly in the gaps.
\end{lemma}
\begin{proof}
The fixed interval $[1/2,1]$ gives
$u(t)\lesssim\log(2+|t|)$ on the real axis by
\eqref{eq:ellipse}. Let $f_I$ equal the semicircle on
the right of \eqref{eq:semi} without $C$, extended by zero
outside $I$. The function $f=\sum f_I$ is continuous since
the gaps are disjoint and only finitely many have length
above a given threshold.

For $y>0$ let $\mathcal P_y$ be convolution with the
Poisson kernel $y/(\pi(x^2+y^2))$. For fixed $x\in I$,
\begin{equation}\label{eq:self}
 (\mathcal P_y f_I)(x)
    =\im\sqrt{(x+\mathrm i y-c_I)^2-l_I^2}-y
    = f_I(x)-y+O_x(y^2).
\end{equation}
Indeed choose the branch asymptotic to $z-c_I$ in the
upper half-plane. Subtracting $\im z$ from the imaginary
part gives a harmonic function with the specified continuous
boundary data and limit zero at infinity. At an interior point
of the gap the first vertical derivative of the imaginary
part of the square root vanishes. For the other gaps integration of the semicircles gives
\[
       \sum_{J\ne I}(\mathcal P_y f_J)(x)
           \le\frac y2\sum_{J\ne I}\frac{l_J^2}{\dist(I,J)^2}
           \le y/4 .
\]

If $\max_{[-1,1]}(u-Cf)=M>0$, the maximum occurs at some
$x\in I$. Here $u$ is harmonic in a neighborhood, since
$|P(x)|>1$. Apply \eqref{eq:poisson} on the two sides.
Bounding the contribution from outside $[-1,1]$ by $C_0 y$,
with $C_0$ absolute, gives
\[
     u(x\pm\mathrm i y)\le M+C f_I(x)
                       -(3C/4-C_0)y+O_x(C y^2).
\]
The average of the left sides is $u(x)+O_x(y^2)$, impossible
when $C>2C_0$ and $y$ is small. This proves \eqref{eq:semi}.

On the real interval each semicircle is bounded by a constant
times the square root of the distance to $E$. At the outer
endpoints use the fixed intervals $[-1,-1/2]$ and $[1/2,1]$
in \eqref{eq:ellipse}. For every $x_0\in E$ this yields
$u(t)\le C'|t-x_0|^{1/2}$ for all real $t$, including the
tails by logarithmic growth. Use \eqref{eq:poisson} at a
nearest point to $z$.
\end{proof}

\subsection{The family of intervals}

From now on $m\ge2$. Recall \eqref{eq:scale} and take $j_0$
large enough that $b_{j_0}<1/16$ and $S_j\le b_j^2/100$
for $j\ge j_0$. Put $t_0=b_{j_0}/200$.
For $0\le t\le t_0$ define $E_t$ by the following deletions
from $[-1,1]$.
\begin{enumerate}
\item At each center $b_j\ge100t$, $j\ge j_0$, remove the
open interval of half-length $\max(S_j,t)$.
\item When $t>0$ and $k$ is the last index in the first
step, also remove $(-t,b_{k+1}+t)$.
\end{enumerate}
The single interval in the second step keeps the remaining
centers from crowding together at scale $t$.

All these sets satisfy \eqref{eq:interaction}.
Indeed, for the gaps in the first step the half-lengths
$l_j\le b_j/100$ satisfy
\[
      \sum_j (l_j/b_j)^2
       \le\sum_{j\ge j_0}(b_j/100)^2+\tfrac43\,10^{-4}
       <0.001 .
\]
Distances between them are at least $0.48$ times the larger
center. The last gap, if present, has half-length at most
$0.26 b_k$ and is at distance at least $0.48 b_j$ from each
of the first-step gaps. Thus the sum in \eqref{eq:interaction}
is at most $(0.001+0.26^2)/0.48^2<1/2$.

\begin{lemma}\label{lem:family}
Suppose $\nn P_{E_s}\le1$, $0\le s\le t_0$, and use $u$ as
in Lemma~\ref{lem:gap}. Uniformly in $s,t,j$ we have
\begin{align}
    u(x)&\le C s &&(x\in E_t,\ 0\le t\le t_0),\label{eq:move}\\
    u(z)&\le C(S_j+s+|z-b_j|)
                    &&(|z-b_j|\le 1/4).\label{eq:gapcenter}
\end{align}
\end{lemma}
\begin{proof}
Every $x\in E_t$ has
$|x-b_j|\ge\max(S_j,t)$ for every $j$, also for the
centers covered by the last gap since $S_j\le b_j^2/100$
and $b_j<100t$ there. Thus any gap of $E_s$ containing $x$
has half-length at most $51s$, giving \eqref{eq:move}.

On the real axis near $b_j$,
\[
               u(x)\le C(S_j+s+|x-b_j|^2).
\]
For the gap at $b_j$ and gaps of half-length at most $51s$
this follows from \eqref{eq:semi}. In any other gap at
$b_i$ we have $|x-b_j|\ge0.49 b_i$ and $S_i\le b_i^2/100$.
On the bounded remaining part of the real axis use the fixed
interval bound. The Poisson integral of the squared term
restricted to $[-2,2]$ is
$O(|\re z-b_j|^2+|\im z|)$ in the stated neighborhood,
by integrating the square of $x-\re z$ first.
The tails contribute $O(|\im z|)$. This proves
\eqref{eq:gapcenter}.
\end{proof}

\section{Two real variables}\label{sec:real}

The real construction uses the same $N,p,S,d,w,V$ as the
complex example. A thin rectangle with straight sides would
introduce the quadratic derivative cost in \eqref{eq:deriv}
in the short direction. We let its width in $X$ depend on
$W$ so that a derivative along its boundary can instead be
estimated at the center of an interval.

\subsection{The set}

Let $\mcB$ be the union of
\begin{equation}\label{eq:base}
             E_t\times[-t^m,t^m],\qquad 0\le t\le t_0 .
\end{equation}
For each $j$ put $a=b_j$, fix a positive integer $D$ with
$2D(m-1)>A(m-\alpha)$, and define
\[
                      R(v)=d(1+v^2)^{-Dp}.
\]
The two additional real regions at this scale are
\begin{align}
       & |X-a|\le V,\qquad |W|\le V,                 \label{eq:square}\\
       & W=wv,\quad |v|\le V/w,\qquad
                         |X-a|\le R(v).              \label{eq:curve}
\end{align}
Let $K$ be the closure of this union over all the blocks and
the background $\mcB$. It is compact in $\R^2$ with nonempty
interior there. We have
\begin{equation}\label{eq:floor}
                  R(v)\le V\quad\text{if }|v|\ge V/(2w)
\end{equation}
for large $j_0$. In fact $\log(d/V)=(m-\alpha+o(1))L$,
whereas $Dp\log(1+(V/(2w))^2)=(2D(m-1)/A+o(1))L$.
Thus the portion of the curve outside the square is well
away from the ends of the $W$ interval.

\subsection{Growth from the background}

Fix $P\in\Pn_n$ with $\nn P_K\le1$.
There is a constant $C$, independent of $n,j$, such that
for complex $h$ and $z$
\begin{align}
 \log|P(x,h)|&\le C n |h|^{1/m}
                         &&(x\in E_t,\ 0\le t\le t_0),\label{eq:vertical}\\
 \log|P(z,h)|&\le C n(S+|z-a|+|h|^{1/m})
                         &&(|z-a|\le1/4).             \label{eq:two}
\end{align}
For real $h$ with $|h|\le t_0^m$ apply
Lemma~\ref{lem:family} with $s=|h|^{1/m}$ to $P(\cdot,h)$.
For larger real $h$, a fixed rectangle in $\mcB$ gives
a bound $C n\log(2+|h|)$ for the indicated first coordinates,
by applying \eqref{eq:ellipse} separately. Now use
\eqref{eq:poisson} in the second variable. In particular
\begin{equation}\label{eq:twodisk}
             \log|P(z,h)|\le C n S
                     \quad (|z-a|\le S,\ |h|\le S^m).
\end{equation}

On a background set \eqref{eq:base}, the $X$ derivative
is $O(n^2)$ by Lemma~\ref{lem:gap} and Cauchy's inequalities
at radius $n^{-2}$. For the $W$ derivative, if $nt\le1$
use \eqref{eq:vertical} at distance $n^{-m}$ from the
real interval. When $nt>1$, compare that interval of
half-length $t^m$ with the disk of radius $4t^m$ in
\eqref{eq:vertical}. Formula~\eqref{eq:deriv} gives
\[
                     C(nt)^2 t^{-m}
                      = C n^m(nt)^{2-m}\le C n^m .
\]
This proves the derivative bounds on $\mcB$.

\subsection{The square and the long direction}

If $n\le1/S$, \eqref{eq:two} gives a uniform bound in a
complex $c n^{-m}$ neighborhood of both small regions,
with $c>0$ sufficiently small. Hence we may take $n>1/S$.
On \eqref{eq:square} compare each real interval of
half-length $V$ with its disk of radius $4V$. Applying
\eqref{eq:deriv} with \eqref{eq:twodisk} gives
$C(nS)^2/V\lesssim n^m$.

We need only consider points in \eqref{eq:curve} with
$R(v)\ge V$, so that $|wv|\le V/2$. Comparing the real
$X$ interval with the disk of radius $4R(v)\le S$ gives
the same bound for the $X$ derivative.

\subsection{The short direction at lower degrees}

Let $1/S<n<\epsilon N$ with a small constant $\epsilon>0$.
For $|h-wv|\le c n^{-m}$,
\begin{equation}\label{eq:middle}
                          |P(a,h)|\le C .
\end{equation}
To see this, use the real interval $[-V,V]$ and the disk of
radius $4V$ as for the square. By \eqref{eq:annulus} the
logarithmic cost is at most $C n S\sqrt{c n^{-m}/V}$,
bounded since $nS>1$ and $m\ge2$. Choose $c$ sufficiently
small for the indicated ellipse. On $|z-a|\le1/N$ the
difference $P(z,h)-P(a,h)$ is bounded by $2e^{C n S}$ by
\eqref{eq:twodisk}. At distance at most $d$ Schwarz's lemma
bounds it by $2N^{1-\alpha+C\epsilon B}$. Fix $\epsilon$
small enough that the exponent is negative. Combining this
with \eqref{eq:middle} and using Cauchy's inequalities gives
the bound $C n^m$ for the $W$ derivative.

\subsection{An interior curve at higher degrees}

We use a parabola supporting the logarithm of the local
width from below. In particular, the
width itself need not be differentiable. We work in
coordinates in which one unit of vertical displacement
corresponds to a displacement of $w$ in $W$.

\begin{lemma}\label{lem:contact}
Let $U>0$, $\ell\ge1$, $b\in\R$, $|b|\le\ell$,
$\Lambda\ge5\ell$, $G\ge1$ and $J\ge2$. Suppose that an entire
function $F$ of two variables satisfies
\begin{align}
    |F(x,t)|&\le1
       &&\bigl(x,t\in\R,\ |t|\le1,\ |x|\le U e^{bt-\ell t^2}\bigr),
       \label{eq:inside}\\
    |F(z,\xi)|&\le e^E
       &&\bigl(z,\xi\in\C,\ |z|\le U e^{2\Lambda},\ |\xi|\le e^G\bigr),
       \label{eq:outside}
\end{align}
where $0\le E\le\min(J\Lambda,J\ell G)$. For every real $|\beta|\le1$,
\[
    U|\partial_1 F(\beta U,0)|\le4eJ^2,
    \qquad |\partial_2 F(\beta U,0)|\le196e\ell J^2 .
\]
\end{lemma}

\begin{proof}
At $t=0$ use \eqref{eq:annulus} on $[-U,U]$ with outer
radius $U e^\Lambda$. On the circle about $\beta U$ of radius
$U/(4J^2)$ we have $g_{[-U,U]}\le1/J$ by \eqref{eq:ellipse}.
Cauchy's estimate gives the first bound.

Write $U_t=U e^{bt-\ell t^2}$, $z(\xi)=\beta U e^{b\xi-\ell\xi^2}$
and $f(\xi)=F(z(\xi),\xi)$. For $|\xi|\le1/4$ and real
$|t|\le1$,
\[
      |z(\xi)|\le Ue^\ell,\qquad
      U e^{-2\ell}\le U_t\le U e^\ell,\qquad
      2|z(\xi)|+U_t\le U_t e^{5\ell}.
\]
The defining quadratic for the ellipse coordinate gives
$e^{g_{[-s,s]}(z)}\le1+2|z|/s$. Thus the cost in
\eqref{eq:annulus} from $[-U_t,U_t]$ to $z(\xi)$, using
outer radius $U_t e^\Lambda$, is at most $5\ell E/\Lambda\le5\ell J$.
This bounds $\log|F(z(\xi),t)|$ for the entire real
interval $|t|\le1$. Keeping $z(\xi)$ fixed, pass from that
interval to $\xi$ using the outer disk of radius $e^G$.
Since $g_{[-1,1]}(\xi)\le 2|\xi|\le1$, the additional
cost is at most $E/G\le\ell J$. Consequently
\[
               |f|\le e^{6\ell J}\quad\text{on }\D(0,1/4),
       \qquad |f|\le1\quad\text{on }[-1/8,1/8].
\]
Apply \eqref{eq:annulus} once more, now to $f$ at the
midpoint. On $|\xi|\le1/(192\ell J)$ the ellipse parameter
is at most $16|\xi|\le1/(12\ell J)$ and the logarithmic
denominator is $\log 2\ge1/2$. Thus $|f'(0)|\le192e\ell J$.
As $|z'(0)|\le U\ell$, the chain rule and the first
bound prove the second.
\end{proof}

Apply the lemma when $n\ge\epsilon N$. Write $k=n/N$,
$\ell=Dp$ and fix $v$ with $R(v)\ge V$. Set
\[
   U=R(v),\quad b=-\frac{2\ell v}{1+v^2},\qquad
   F(z,\xi)=P(a+z,w(v+\xi)).
\]
We have $|b|\le\ell$. The inequality $\log(1+x)\le x$
for $x>-1$ gives
\[
   \log\frac{R(v+t)}{R(v)}
    =-\ell\log\left(1+\frac{2vt+t^2}{1+v^2}\right)
    \ge bt-\ell t^2.
\]
Thus \eqref{eq:curve} gives \eqref{eq:inside}, since
$|wv|\le V/2$ and $w\le V/2$.
Use
\[
   \Lambda=\tfrac12\log(S/d),\qquad
   G=\log(S^m/(2w)),\qquad E=C n S .
\]
Indeed $U e^{2\Lambda}\le S$ and $w(|v|+e^G)\le S^m$,
so \eqref{eq:twodisk} gives \eqref{eq:outside}. By \eqref{eq:ratios}
we have $\Lambda\asymp L$, $\ell=o(L)$ and
$\ell G\asymp L$. We may take $J=C_\epsilon k\ge2$ for
a sufficiently large constant independent of $j,n,v$.
Hence
\[
 w|\partial_W P(a+\beta R(v),wv)|\lesssim_\epsilon p k^2 .
\]
Now $p k^2/w=k^2 N^m\le C_\epsilon n^m$ for $m\ge2$.
In particular the estimate holds at $m=2$ without any
slack in the power of $n$. This completes the proof of
\eqref{eq:AMI} on the real set.
\section{The extremal function on the real example}\label{sec:realgrowth}

\subsection{A polynomial concentrated at one gap}

Write $T_l$ for the Chebyshev polynomial with
$T_l(\cos\theta)=\cos(l\theta)$. The normalized Fej\'er
polynomial
\[
    F_l(y)=\frac{1-T_l(y)}{l^2(1-y)},\qquad F_l(1)=1
\]
has degree $l-1$. From the squared sine quotient,
\begin{equation}\label{eq:Fejer}
         0\le F_l(y)\le\min\{1,2/(l^2(1-y))\}
                                      \qquad(-1\le y<1).
\end{equation}
At scale $j$ use
\[
    l=\lfloor N/p\rfloor,\qquad q=\lceil m p\rceil,
    \qquad y=1-(X-a-d)^2/4,\qquad \sigma=1-S^2/32 .
\]
Consider the real polynomial
\begin{equation}\label{eq:rwitness}
       Q_j(X,W)=\frac{T_N(y/\sigma)}{T_N(1/\sigma)}
                  F_l(y)^q (X-a)W^p .
\end{equation}
Its degree is at most $C_m N$. On $[-1,1]$ in $X$, the
variable $y$ is in $[0,1]$, and the first two factors have
modulus at most one. When $|X-a-d|\ge S/2$, we have
$y\le\sigma$ and the first factor is at most $2 e^{-N S/8}$
in modulus by $\operatorname{arcosh}(1/\sigma)\ge S/8$.

Put $H_j=d w^p$. On the region \eqref{eq:curve} at this scale,
\[
                  |Q_j|\le H_j
                     \left(\frac{|v|}{(1+v^2)^D}\right)^p
                       \le 2^{-p}H_j .
\]
The square contributes at most $V^{p+1}$, which divided by
$H_j$ is at most $N^{-m+\alpha+m/A+o(1)}=o(2^{-p})$.
For $X\in E_t$ we have
$|X-a-d|\ge\max(t,S)/2$.
By \eqref{eq:Fejer}, the product $F_l(y)^q t^{mp}$ is at
most $(C/l)^{mp}$. Indeed $F_l(y)\le\min(1,C/(l t)^2)
\le C'/(l t)$ for $t>0$. On the background the ratio to $H_j$
is therefore at most
\[
           4e^{-NS/8}d^{-1}(C/l)^{mp}w^{-p}
                 \le N^{-B/8+\alpha+(m-1)/A+o(1)}
                 =o(2^{-p}).
\]
On the small regions belonging to all other indices
$|X-a-d|\ge b_j/4$ by the geometric spacing of the $b_j$.
The Fej\'er factor alone is then at most
$(C p^2/N^{7/4})^{mp}$, which is $o(2^{-p}H_j)$.
We conclude that
\begin{equation}\label{eq:attain}
        \nn{Q_j}_K\le 2^{-p}H_j,\qquad Q_j(a+d,w)=H_j .
\end{equation}
The point $(a+d,0)$ belongs to \eqref{eq:curve}, so this
proves the lower bound in \eqref{eq:modulus} at real points
by \eqref{eq:profile}.

For the lower bound in \eqref{eq:Markov}, observe that the
origin belongs to $K$ and $|W|\le C|X|^m$ throughout $K$.
Indeed every $E_t$ with $t>0$ avoids $(-t,t)$, and on the
small regions $|X|\ge b_j/2$ and $V_j=o(b_j^m)$.
With $q_0=\lceil m\rceil$ take
\[
                    F_l(1-X^2/2)^{q_0} W .
\]
The derivative in $W$ at the origin is one. By
\eqref{eq:Fejer} the norm is at most $C l^{-m}$ and the
degree is at most $2q_0 l+1$. This proves the lower bound
at all large degrees.

\subsection{An upper bound at real points}

We prove for $P\in\Pn_n$, $\nn P_K\le1$ and real points
$(x',y')$ at coordinate distances at most $r$ from a point
$(x,y)$ of the construction that
\begin{equation}\label{eq:realmod}
                  \frac1n\log|P(x',y')|\le C\GH_m(r).
\end{equation}
Only small $r$ are needed. We give separate estimates at
the background, the square and the curve.

At a background point with $x\in E_t$, first fix any
$X\in E_t$ and vary the second coordinate.
If $r\ge t^m/2$, \eqref{eq:vertical} bounds
$\log|P(X,y')|/n$ by $C r^{1/m}$. If $r<t^m/2$,
use \eqref{eq:annulus} from $[-t^m,t^m]$ to radius $4t^m$
with \eqref{eq:vertical}. The bound is
$C t\sqrt{r/t^m}\le C r^{1/m}$.
Now vary the first coordinate, using Lemma~\ref{lem:gap}
after dividing by $e^{C n r^{1/m}}$. The additional cost
is $O(\sqrt r)$, which suffices.

On the two small regions, if $r\ge V/2$ use
\eqref{eq:two} directly, since $d\le S\lesssim r^{1/m}$.
If $r<V/2$ and the point is on the square, apply
\eqref{eq:annulus} first to one and then the other coordinate
with the outer bound \eqref{eq:twodisk}. The resulting cost is
$C S\sqrt{r/V}\le C' r^{1/m}$.
Indeed, for all real first coordinates in the square one
can enlarge the second interval, then for each enlarged
second coordinate one has the same outer bound in the first.

It remains to consider $r<V/2$ and a point on the curve
region outside the square. Write $y=wv$, $y'=wv'$, and
$T(u)=\max(V,R(u))$. Now $|y|\le V/2$ by \eqref{eq:floor},
so $|y'|\le V$ and the horizontal interval at $y'$ has
half-length at least $T(v')$. We have
\begin{equation}\label{eq:ratio}
     \frac{|x'-a|}{T(v')}
          \le (1+r/V)(1+r/w)^{2Dp}.
\end{equation}
In fact $\sqrt{1+(v')^2}\le\sqrt{1+v^2}+|v'-v|$.
If the left side is at most one the estimate is immediate.
Otherwise take the ellipse estimate in $X$ from the interval
of half-length $T(v')$ to the disk of radius $S$. Since
$\log(S/T(v'))\gtrsim L$, this gives
\begin{align*}
 \frac1n\log |P(x',y')|
     &\le\frac C N
             \operatorname{arcosh}\frac{|x'-a|}{T(v')}\\
     &\le \frac{C'}{N}
        \left(\sqrt{p\log(1+r/w)}+p\log(1+r/w)\right)
       \le C''\frac pN(r/w)^{1/m}.
\end{align*}
The ellipse is admissible since $|x'-a|\le d+r=o(S)$.
The second inequality follows from \eqref{eq:ratio} and
$\operatorname{arcosh}(e^s)\le C(\sqrt{s}+s)$ for $s\ge0$.
The last uses $m\ge2$. This proves \eqref{eq:realmod} by
\eqref{eq:profile}.

\subsection{Passage to complex points and to the hull}

The real estimate is uniform and hence holds up to the closure.
Given $z$ at distance at most $r$ from $K$, restrict $P$ to
the complex line through $\re z$ in the real direction
$\im z/|\im z|$ if $\im z\ne0$. On this line at a real
parameter $t$ near zero the normalized logarithm is bounded
by $C\GH_m(r+|t|)$ by \eqref{eq:realmod}. Outside this
interval the bound $C'\log(2+|t|)$ follows from a fixed
rectangle. Using \eqref{eq:poisson} as in
Section~\ref{sec:tools}, with
$\GH_m(r+|t|)\lesssim\GH_m(r)+\GH_m(|t|)$, gives the
desired $C''\GH_m(r)$ at $z$. This proves the upper bound
in \eqref{eq:modulus}.

The real set is polynomially convex. A nonreal coordinate is
separated by Chebyshev polynomials on a real interval. A real
point $x$ outside the set is separated by
$1-c\sum_i(z_i-x_i)^2$ for small $c>0$.
For the complex example one can pass to the polynomial hull.
All polynomial norms, including norms of directional derivatives,
are unchanged. So too are $V_K$ and its global modulus. This
finishes the proof of Theorem~\ref{thm:main}.

\section{Higher derivatives at the same exponent}\label{sec:higher}

For $1\le k\le n$ define
\[
   D_{n,k}(K)=
       \sup_{\substack{P\in\Pn_n,\ \nn P_K\le1\\|\beta|=k}}
          \left(\frac{(k!)^{m-1}\nn{D^\beta P}_K}{n^{mk}}
          \right)^{1/k}.
\]
A uniform bound in $n,k$ is precisely \eqref{eq:VMI}.

\begin{corollary}\label{cor:higher}
For both examples in Theorem~\ref{thm:main},
\[
       \max_{1\le k\le n}D_{n,k}(K)
                   \asymp \left(\frac{\log n}{\log\log n}\right)^{m-1}
                            \qquad (n\to\infty).
\]
The lower bound holds using only derivatives in $W$ of order
comparable to $\log n/\log\log n$.
\end{corollary}

\begin{proof}
Write $B_n=(\log n/\log\log n)^{m-1}$ for large $n$.
The degrees of \eqref{eq:complexwitness} and \eqref{eq:rwitness}
are at most $C_m N$. Choose the largest scale index with
$C_m N\le n$. Then $N\asymp n$. In the complex example take
the derivative of order $p$ in $W$ at $(\zeta,0)$, and in
the real example at $(a+d,0)$. After normalization the
modulus is at least $p!/w^p$ in each case. Thus
\[
               D_{n,p}(K)\ge
                 \frac{(p!)^{m/p}}{n^m w}
                        \gtrsim p^{m-1}\asymp B_n .
\]

For the reverse inequality take
$r=(k/n)^m/B_n$. This is uniformly small, and
$\log(1/r)\le C_m\log n$. The upper bound in
\eqref{eq:modulus} gives $n v_K(r)\le C k$.
On the complex ball of radius $r$ about any point of $K$
a normalized polynomial has norm at most $e^{Ck}$.
Cauchy's inequalities bound its order $k$ derivatives by
$k!(C'/r)^k$. Substitution and $k!\le k^k$ prove the claim.
\end{proof}

Replacing $B_n$ by $(\log n)^{m-1}$ in this upper-bound
argument and using \eqref{eq:BP} gives the corresponding
general estimate for sets satisfying \eqref{eq:AMI}.
The examples determine its logarithmic power. It remains
to decide whether the iterated logarithm in the denominator
of \eqref{eq:modulus} can always be included, or whether
other sets have larger growth.

\begingroup
\small
\phantomsection
\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/89d51eec80a48e67158bf21c7e25faf5507f4c1b/green-endpoint}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/89d51eec80a48e67158bf21c7e25faf5507f4c1b/green-endpoint/Routes.lean}{Formal statements}}\par

\endgroup
\end{document}